\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}{Lemma}
\DeclareMathOperator{\End}{End}\DeclareMathOperator{\Hom}{Hom}
\newcommand{\Gm}{\mathbb G_m}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\title{Eventually periodic return sets on semiabelian varieties in positive characteristic}
\author{requirebuzz}\date{}
\begin{document}\maketitle
\begin{abstract}
Let \(G\) be a semiabelian variety over an algebraically closed field strictly larger than the algebraic closure of a finite field. Every orbit-return set for every regular self-map of \(G\) is eventually periodic if and only if the torus has rank at most one and the abelian quotient has at most one supersingular elliptic factor up to isogeny. In contrast, allowing arbitrary monic integral linear recurrence sequences makes the mixed quotient \(\mathbb G_m\times E\), for \(E\) supersingular, an additional obstruction.
\end{abstract}
Call a set of nonnegative integers eventually periodic if it is, up to finitely many elements, a finite union of arithmetic progressions. A recurrence below means a sequence of points in an abelian group satisfying a monic integral linear recurrence.
\begin{theorem}\label{main}
Let \(K\supsetneq\overline{\mathbb F}_p\) be algebraically closed and \(G\) semiabelian over \(K\). Write \(t\) for the dimension of its torus and \(s\) for the multiplicity, up to isogeny, of the supersingular elliptic isogeny class in its abelian quotient. The following are equivalent:
\begin{enumerate}
\item For all regular self-maps \(f:G\to G\), points \(x\) and closed subvarieties \(V\), the set \(\{n\ge0:f^n(x)\in V\}\) is eventually periodic.
\item The same statement holds for all translations.
\item \(t\le1\) and \(s\le1\).
\end{enumerate}
\end{theorem}
\begin{theorem}\label{rec}
If the orbit in Theorem \ref{main} is replaced by an arbitrary recurrence in \(G(K)\), the property holds exactly when no connected semiabelian subgroup of \(G\) surjects onto \(\Gm^2,E^2,\Gm\times E\), or a variety isogenous to one of these, where \(E\) is supersingular elliptic.
\end{theorem}
If \(K=\overline{\mathbb F}_p\), the finitely generated group of a recurrence is finite, so the property always holds. A finite number of initial indices never affects our conclusions.

\section{Two height lemmas}
\begin{lemma}\label{sunits}
Over a number field fix a finite set \(S\) of places including the infinite places. Suppose \(\sum_{i=1}^\ell a_i u_i=0\) is nondegenerate (no proper nonempty vanishing subsum), with \(u_i\) nonzero \(S\)-units and \(h(a_i)=O(\log(2+n))\). Then \(h(u_i/u_j)=O(\log(2+n))\) for every \(i,j\).
\end{lemma}
\begin{proof}
Put \(x_i=a_iu_i\) and \(H=h([x_1:\cdots:x_\ell])\). If the claim fails, pass to a sequence with \(H/\log(2+n)\to\infty\), and pass to a fixed linear subspace of minimal dimension containing infinitely many of these vectors. For each minimally dependent subset of coordinate forms on this subspace, the projective height \(H'\) of the corresponding coordinates is \(o(H)\). Indeed, absorb fixed multipliers into the coordinates, making their dependence \(z_1+\cdots+z_{d+1}=0\). The case \(d=1\) is immediate. If \(H'\gg H\) along a subsequence, at each place in \(S\) omit a largest coordinate, fixing the omitted indices by passing to a subsequence. The remaining \(d\) forms are independent. The logarithmic sum of the deleted maxima equals \(H'+O(\log(2+n))\), since each coordinate has total absolute logarithm outside \(S\) bounded by \(O(\log(2+n))\). The product formula thus makes the product of the retained values at \(S\), divided by the product of the local maximum norms to the power \(d\), at most \(\exp(-(d+1)H'+o(H'))\). Heights with all \(d+1\) coordinates or any independent \(d\) differ by a bounded amount. The number-field subspace theorem gives an additional fixed relation on a further infinite subsequence, contradicting minimality. Finally, the graph joining coordinates in the same minimally dependent set is connected: otherwise the component spans form a direct sum, so the relation \(\sum_i x_i=0\) splits into proper zero sums. The triangle inequality for heights then makes all ratio heights \(o(H)\), contradicting \(H\le\sum_i h(x_i/x_1)\).
\end{proof}
\begin{lemma}\label{rig}
Let \(\alpha\) be algebraic with all conjugates of equal absolute value \(>1\), and let a conjugate \(\beta=\sigma\alpha\) be multiplicatively independent from \(\alpha\). Suppose ratios of distinct nonzero \(\lambda_i\) are not roots of unity. If
\[
\sum_i P_i(n)\lambda_i^n=\sum_j b_j\alpha^{m_j},\qquad m_j\ge0,
\]
with algebraic coefficients, has solutions for infinitely many distinct \(n\), all nonzero \(P_i\) are constant.
\end{lemma}
\begin{proof}
Discard zero terms and finitely many polynomial roots and partition the terms into minimal zero sums; keep an infinite subsequence with a single partition. Lemma \ref{sunits} keeps two distinct left terms out of the same block, since their unit ratio has height growing linearly in \(n\). Every left term is paired with at least one right term. Thus \(h(\lambda_i^n/\alpha^{m_j})=O(\log n)\) within its block. Independent algebraic \(S\)-units have linearly independent vectors in the real logarithmic unit lattice, giving a lower bound proportional to \(n\); hence \(\lambda_i^D=\alpha^a\) for integers \(D>0,a\). Write \(n=Dh+r\) on one progression, obtaining \(P_i(n)=\sum_j c_j\alpha^{z_j}\) with integral \(z_j\). If \(P_i\) is not constant, \((P_i(n),P_i^\sigma(n))\) lies on a fixed algebraic plane curve. Pull the curve back to a torus by the two Laurent sums in the \(\alpha\)- and \(\beta\)-coordinates. Laurent's toric Mordell--Lang theorem makes the preimage on the finitely generated group of indexed points a finite union of cosets in \(\Z^k\). On a line \(z=z_0+hv\) in any such coset the two outputs are Laurent polynomials in \(\alpha^h,\beta^h\), and are conjugate as Laurent polynomials. If one is nonconstant, both are; density of \((\alpha^h,\beta^h)\) in the two-dimensional torus then contradicts the plane curve. Thus each coset contributes just one value of \(P_i(n)\), impossible for nonconstant \(P_i\).
\end{proof}
A Frobenius eigenvalue of an abelian variety over a finite field with no supersingular elliptic factor satisfies the hypothesis on \(\alpha\). Otherwise all ratios of conjugates are roots of unity (use their equal absolute values), a power of \(\alpha\) is rational, and after squaring it is the positive square root of the new field size. The finite-field isogeny classification after base extension then gives a supersingular elliptic factor.

\section{Equations with independent Frobenius exponents}
Every regular self-map is a translation plus a group endomorphism: a torus fiber has constant image in the abelian quotient, and after subtracting the induced base homomorphism the usual rigidity for semiabelian varieties applies. The endomorphism ring embeds in the product of those of the torus and abelian quotient, since a morphism from an abelian variety to a torus is zero. Thus every group endomorphism satisfies a monic integral polynomial. Differences of an affine orbit evolve under that endomorphism, so the orbit is a recurrence. Any arithmetic subsequence of a recurrence is again a recurrence, by taking powers of the integral companion operator; adding constants is also permitted. In the finitely generated group of its initial entries, membership in a given coset is eventually periodic by Skolem--Mahler--Lech on the free quotient and by eventual periodicity of finite-state recurrences on torsion.

Take the irreducible components of the closure of \(V\) intersected with the finitely generated group of the recurrence. By Hrushovski, in the form of Xie--Yang, Theorem 2.1, each is \(x_0+u^{-1}(X_0)\), where \(u:G_1\to G_0\) is a surjective homomorphism from a connected subgroup of \(G\) to a semiabelian variety over a finite field. Restrict to the finitely many progressions on which the sequence lies in \(x_0+G_1\), translate and apply \(u\). Enlarge its finitely generated point group by adjoining all Frobenius translates, still finitely generated because Frobenius satisfies a monic integral polynomial. Moosa--Scanlon, in Xie--Yang, Theorem 2.4, expresses the intersection with \(X_0\) as finitely many \(S+\Lambda\), where \(S\) is a translate of a sum of independent Frobenius half-orbits (split each orbit into residue classes to unify their powers). If \(H\) is the identity component of the closure of \(\Lambda\), then \(S+\Lambda+H(K)\subset X_0\). Absorb the finite components of \(\overline{\Lambda}\) into the constants and divide by \(H\). For the quotient \(\pi\), the inverse image of \(\overline{\pi(S)}\) lies in \(X_0\): the quotient is open and the inverse image of \(\pi(S)\) lies there by construction. Consequently equations with \(\pi(S)\) are necessary for at least one branch, and equations with its closure suffice in that branch. This distinction will be used below.

A semiabelian variety over a finite field splits up to isogeny since its extension class is torsion. Its connected subgroups descend to finite extensions: on a split isogeny cover the torus is given by a lattice and the abelian subvariety by a rational endomorphism idempotent, which descends. Thus by splitting exponent residue classes once more we may assume we are acting on an isogeny cover
\[
U=\Gm^{t'}\times E^{s'}\times B
\]
of \(G_0/H\), where \(B\) has no supersingular elliptic factors. We have \(t'\le t,\ s'\le s\) by the torus and abelian-quotient exact sequences. Enlarge the finite field sufficiently so the common Frobenius operation \(D\) on the cover acts by \([Q^2]\) on the torus, by \([Q]\) on \(E^{s'}\), and semisimply on \(B\), with \(Q\) a positive power of \(p\). Lift the recurrence to \(U(K)\) by lifting its initial entries and running its recurrence. The kernel of the isogeny on geometric points is finite, so after finitely many choices of the constant term one must solve
\begin{equation}\label{feq}
 z_n=b_0+\sum_i D^{m_i} b_i,\qquad m_i\ge0.
\end{equation}
The original return condition holds whenever the corresponding point lies in the closure of a right-hand set in \eqref{feq}.

Take finitely generated \(D\)-invariant groups containing the entries in the separate factors. Their torsion equations can be fixed first by choosing finitely many exceptional values and arithmetic residue classes independently for \(n\) and each \(m_i\), since each torsion projection evolves by an integral recurrence. Work on free coordinates over a number field. On each Frobenius eigencoordinate in \(B\), combine left terms whose characteristic roots have root-of-unity ratio after restricting \(n\) to progressions. By Lemma \ref{rig}, any branch contributing infinitely many indices has only pure exponential terms on the left in these coordinates.

For coordinates with pure exponential terms, partition each equation into nondegenerate zero sums. The ordinary \(S\)-unit theorem fixes all ratios in each block up to finitely many choices. A fixed ratio between two right-hand terms in one coordinate requires \(m_i-m_j\) fixed because their base is the same non-root of unity. A fixed ratio with a left term either allows at most one \(n\), or requires \(m_i=u_i n+v_i\) with rational coefficients, obtained by taking ratios between two solutions. Left-left ratios similarly impose a progression or a singleton. Combine all ratio conditions: group the \(m_i\) by the linked differences. Apart from finite sets of \(n\), the combined constraints either are inconsistent or give a progression in \(n\) and two kinds of groups, those fixed affinely in \(n\) and those each moving in their own nonnegative arithmetic progression with fixed differences between the member indices. For example, joining a free group to any exponent fixed affinely forces the entire group; consistency between two affine requirements on a group either is identical or fixes \(n\). Congruences only further restrict the progression in the relevant single free variable, and nonnegativity of any affine fixed index either shortens the \(n\)-progression or makes it finite. There are no hidden inequalities between free groups: the fixed-ratio block equations imply the zero sums on the entire branch even if extra proper subsums also vanish there. A moving group contributes \(Q^{2h_i}U_i\) and \(Q^{h_i}W_i\) in the remaining toric and elliptic free coordinates, and its torsion contributions are fixed.

\section{The recurrence obstruction}
Without any forbidden quotient, \(t'+s'\le1\). In fact the factors in the finite-field quotient \(G_0/H\) split up to isogeny, and any two of the indicated factors would supply a forbidden quotient of \(G_1\) by composition with an isogeny going back to the product. If all coordinates are pure exponentials we have already finished. Otherwise a single one-dimensional factor remains untreated. If a free group contributes nonzero there, varying it for fixed \(n\) produces infinitely many values, dense in that factor. Other factors and the torsion are held fixed; thus the closure admits the whole progression in \(n\). If no free group contributes, one gets an ordinary linear recurrence equality, whose zero set is eventually periodic by Skolem--Mahler--Lech. The finitely many branch contributions cover all original hits and all added hits are legitimate by the closure argument.

Conversely, on \(\Gm^2\) use \([n]P\) with \(P=(u,1-u)\) for transcendental \(u\), and the curve \(x+y=1\); all \(n=p^k\) hit and no infinite arithmetic progression hits because \(u,1-u\) are multiplicatively independent (use the valuations at 0 and 1). On \(E^2\) choose a smooth irreducible ample curve over \(\overline{\mathbb F}_p\) and its generic \(K\)-point \(P\). For a suitable \(Q\), \([Q]\) is a Frobenius power fixing the curve, hence all \(n=Q^k\) hit. An arithmetic progression of hits would put a translate of a positive-dimensional subgroup in the curve, impossible for an irreducible ample curve in an abelian surface. On \(\Gm\times E\) use the graph of a nonconstant rational function \(g\) on \(E\), defined over a finite extension, intersected with \(\Gm\times E\); this graph is closed there, by the graph in \(\mathbb P^1\times E\). At its generic point \((u,P)\), take \(([n^2]u,[n]P)\). This is a recurrence (third differences vanish), and all \(n=Q^k\) hit, because the two Frobenius weights are \(Q^2\) and \(Q\). A positive \(n\) hitting the graph yields the identity \(g\circ[n]=g^{n^2}\) as rational functions. Counting distinct zeros forces the prime-to-\(p\) part \(n_{p'}\) to equal 1: the left has \(n_{p'}^2\) times as many zeros in its support, by separable degree of multiplication on a supersingular elliptic curve, but the right has the original support. Hence no infinite arithmetic progression hits. Lift all these recurrences by arbitrary initial lifts and the same monic relation, taking the inverse image of the target curve. This proves Theorem \ref{rec}. Translation in the first example lifts within the torus; translation in the second lifts under the surjection from \(G\) via its abelian quotient to \(E^2\). A subgroup example is also an example for \(G\) since its target curve is closed in \(G\). These establish necessity in Theorem \ref{main}.

\section{The mixed orbit case}
Suppose \(t,s\le1\); the remaining case is \(t'=s'=1\). In a progression of the original affine orbit inside \(x_0+G_1\), its successive differences are \(d_n=\psi^n d_0\) with \(\psi=\phi^b\), where \(\phi\) is the group endomorphism part and \(b\) the progression step. The closure of their generated group has a \(\psi\)-stable identity component \(L\subset G_1\); some integer \(N>0\) sends each difference into \(L\). The quotient map composed with a quasi-inverse of the isogeny, projected to \(J=\Gm\) or \(E\), and cleared of denominators, gives \(a:L\to J\). The space \(\Hom^0(L,J)\) has dimension at most one as a left module over \(\End^0(J)\): for the torus use injectivity upon restriction to the torus of \(L\), and for \(E\) use the abelian quotient and Poincar\'e reducibility. If \(a=0\), the original coordinate of the difference is torsion. Otherwise \(a\psi=c\,a\) with \(c\in\End^0(J)\), so free coordinates of the difference are obtained from \(c^n a(Nd_0)\) by harmless rational rescaling. The minimal polynomial of \(c\) over \(\Q\) is irreducible and separable because it generates a commutative field inside the endomorphism division algebra. Summation produces pure exponentials for \(c\ne1\), with \(c=0\) affecting only initial entries, and an affine sequence for \(c=1\). This reasoning does not assume that the original subgroup or the original quotient is invariant under the self-map.

If either coordinate is pure exponential the one-dimensional argument applies to the other factor. Otherwise the two remaining equations on a branch have left sides \(An+B-R(n)\) and \(Cn+D_0-S(n)\) with \(A,C\ne0\) and \(R,S\) pure exponential of positive real bases (those fixed exponents arise from powers of \(Q\) with rational slopes on the branch). Omit free groups zero on both coordinates. A free group supported in just one coordinate fills that entire one-dimensional fiber. If any other group moves the second coordinate, the resulting closures fill their product; otherwise membership of the second coordinate is a recurrence equality. If two or more free groups contribute to both coordinates, each has closure either the entire surface or containing an irreducible curve dominant on each factor. The sum of any two such curves is dense in the surface: otherwise every translate of one by the other equals the same curve, giving a positive-dimensional stabilizer, but the only one-dimensional connected subgroups in \(\Gm\times E\) are the two coordinate factors. This would contradict dominance of both projections. All these closures give legitimate hits for each fixed \(n\) in the branch as before.

If no group moves, Skolem--Mahler--Lech applies. Finally suppose exactly one group contributes on both sides. Project the first coordinate by a linear functional sending its nonzero contributing vector \(U\) to 1, and the second by one sending \(W\) to 1 and not killing \(C\). Such a functional exists over the infinite coefficient field. The projected left sides must be \(Q^{2h}\) and \(Q^h\). Subtract the square of the second from the first: this is an exponential polynomial with positive bases, and its coefficient at base 1 has a nonzero quadratic term; any other contribution is at most linear in \(n\). Domination by the largest nonvanishing base gives only finitely many zeros. Hence every branch of the genuine orbit meets the stated criterion and Theorem \ref{main} follows.

\section*{Prior work}
The finite-field reduction uses Hrushovski's positive-characteristic Mordell--Lang theorem and the \(F\)-set theorem of Moosa and Scanlon, as stated in Xie--Yang, \emph{On the dynamical Mordell--Lang conjecture in positive characteristic}, \href{https://arxiv.org/abs/2403.09181}{arXiv:2403.09181}, Theorems 2.1 and 2.4. Their Example 3.6 already gives a nonperiodic supersingular example. Corvaja--Ghioca--Scanlon--Zannier, \href{https://arxiv.org/abs/1802.05309}{arXiv:1802.05309}, connect the isotrivial case to exponential equations. Xie--Yang, \href{https://arxiv.org/abs/2504.01563}{arXiv:2504.01563}, Definition 1.6, define the \(\mathrm{DML}_0\) property and treat split products with separated degrees. Our classification concerns this strongest return-set property, not the full positive-characteristic dynamical Mordell--Lang conjecture. Other inputs are the number-field subspace and \(S\)-unit theorems, Laurent's theorem on tori, the Skolem--Mahler--Lech theorem, and the finite-field isogeny classification.

\medskip\noindent AI tools used: ChatGPT
\end{document}